\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[textwidth=157mm,textheight=238mm,headsep=6mm,footskip=11mm]{geometry}
\usepackage{amssymb,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Admissible subsets and recurrent prime gaps with unbounded preceding gaps},
  pdfauthor={Adnan Ahmad},
  pdfsubject={Additive and combinatorial number theory},
  pdfkeywords={prime gaps, admissible tuples, difference sets, lower Banach density}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Pm}{\mathcal P_{-}}
\newcommand{\db}{\underline d_{\mathrm B}}
\newcommand{\cA}{\mathcal A}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\card}[1]{\lvert #1\rvert}

\title[Admissible subsets and recurrent prime gaps]{Admissible subsets and recurrent prime gaps\\
with unbounded preceding gaps}
\author{Adnan Ahmad}
\date{17 December 2026}

\begin{document}
\begin{abstract}
We prove that every set of $295$ integers contains an admissible
$50$-element subset. The key step is to delete intersecting residue
classes for two prime moduli simultaneously. Let $\Pm$ denote the set of
prime gaps that occur immediately after arbitrarily large prime gaps.
Every set of $295$ integers has a positive difference in $\Pm$, and the
lower Banach densities of $\Pm$ relative to the positive integers, the
even integers and the multiples of $6$ are at least $1/294$, $1/147$ and
$1/98$, respectively. Moreover, $\Pm$ meets $\{6a,12a,\ldots,510a\}$ for
every positive integer $a$. The extraction theorem also gives
$\delta(2,50)\ge 1/294$ for the extremal density of plausible pairs
introduced by Granville, Kane, Koukoulopoulos and Lemke Oliver.
\end{abstract}
\maketitle

\section{Introduction and results}

Write $p_n$ for the $n$th prime, $g_n=p_{n+1}-p_n$ and $\N=\{1,2,\ldots\}$.
We study the set
\[
 \Pm=\{d\in\N:\ \{g_{n-1}:n\ge2,\ g_n=d\}\text{ is unbounded}\}.
\]
Every $d\in\Pm$ is a de Polignac number, i.e., a gap that occurs
infinitely often between consecutive primes. We obtain quantitative
bounds for $\Pm$ from a finite selection theorem. Recall that a set
$H\subset\Z$ is \emph{admissible} if it omits a residue class modulo
every prime.

\begin{theorem}\label{thm:extract}
Let
\begin{equation}\label{eq:thresholds}
 (q,r)\in\{(1,295),(2,148),(6,99)\}.
\end{equation}
Every $r$-element set $A\subset\Z$ contains a $50$-element set $B$
such that $qB$ is admissible.
\end{theorem}

Successive deletion of a smallest residue class gives the sufficient
threshold $\lceil k\prod_{p\le k}(1-1/p)^{-1}\rceil$ for extracting an
admissible $k$-tuple \cite[(23)]{HW}, \cite[Lemma~2.4]{Gos}. For $k=50$
this yields $361$. Retaining integer parts and optimizing the order of
deletion gives $303$. The reduction to $295$ in Section~\ref{sec:selection}
uses overlaps between classes for distinct moduli.

Write $\Delta(A)=\{y-x:x,y\in A,\ x<y\}$. A set $T\subseteq\N$ is
$\Delta_r^*$ if $T\cap\Delta(A)\ne\varnothing$ for every $r$-element
set $A\subset\Z$. Put $R_q=\{m\in\N:qm\in\Pm\}$ for $q\in\N$ and
write $\db$ for lower Banach density,
\[
 \db(T)=\liminf_{L\to\infty}\ \inf_{b\in\Z_{\ge0}}
       \frac{\card{T\cap(b,b+L]}}{L},\qquad L\in\N.
\]

\begin{theorem}\label{thm:gaps}
For each $(q,r)$ in \eqref{eq:thresholds}, the set $R_q$ is $\Delta_r^*$.
Moreover,
\begin{equation}\label{eq:dens}
 \card{R_q\cap[1,N]}\ge\floor{\frac{N}{r-1}}\quad(N\in\N),
 \qquad \db(R_q)\ge\frac1{r-1}.
\end{equation}
\end{theorem}

We use the Maynard--Tao--Polymath sieve for $50$ linear forms
\cite[Lemma~2 and Appendix~A]{Ford}. A congruence construction isolates
a fixed block of consecutive primes with arbitrarily large exterior gaps.
Its first internal gap belongs to $\Pm$. Applying this construction to
explicit tuples gives the following result.

\begin{theorem}\label{thm:lists}
For every $a\in\N$,
\[
 \Pm\cap\{2a,4a,\ldots,246a\}\ne\varnothing,\qquad
 \Pm\cap\{6a,12a,\ldots,510a\}\ne\varnothing.
\]
Among admissible $50$-element subsets of $6\Z$, the least diameter is
$510$. Up to translation there are exactly twelve sets of this diameter,
each with positive difference set $\{6,12,\ldots,510\}$.
\end{theorem}

The second intersection gives the multiplicative covering
$\N=\bigcup_{j=1}^{85}R_{6j}$, cf.~\cite[Theorem~1.2]{Gos}.
Only the classification of minimum-diameter tuples requires enumeration.

A second application of Theorem~\ref{thm:extract} is independent of the
sieve. For the extremal density of plausible pairs introduced by Granville,
Kane, Koukoulopoulos and Lemke Oliver \cite[(1.1)]{GKKL}, we obtain
\begin{equation}\label{eq:pairrange}
 \frac{1}{294}\le\delta(2,50)\le\frac{1}{210}.
\end{equation}
The upper bound is due to the same authors \cite[Lemma~3.1]{GKKL}.
The lower bound improves their estimate
$\frac1{49}\prod_{p\le50}(1-1/p)=0.00283069\ldots$ in
\cite[(1.2)]{GKKL} by approximately $20.2\%$.

\subsection*{Related work}
The bounded-gap theorems of Zhang \cite{Zhang}, Maynard \cite{Maynard}
and Polymath \cite{Polymath} imply recurrence results for prime
differences. A Kronecker number is a positive difference of infinitely
many pairs of primes, which need not be consecutive. For the set of
Kronecker numbers, Huang and Wu \cite[Theorem~1.6]{HW} state a
$\Delta_{721}^*$ bound. Their formula (23) at $C=50$ gives the threshold
$\lceil360.4796\ldots\rceil=361$. Goswami, Huang and Wu
\cite[Theorem~1.3]{GHW} give the relative lower density bound
$\frac1{360}\prod_{p\le720}(1-1/p)$ among even integers.
Goswami \cite[Theorem~1.1]{Gos} proves that the de Polignac numbers
form a $\Delta_r^*$ set. His Lemma~2.4 permits $r=361$.
For the subset $\Pm$, Theorem~\ref{thm:gaps} gives $r=295$ and relative
lower Banach density at least $1/147$ among even integers.

The congruence argument in Section~\ref{sec:prime} extends the interval
used by Pan \cite{Pan} and by Banks, Freiberg and Turnage-Butterbaugh
\cite{BFTB} beyond both endpoints of the tuple. Pintz's work on ratios of
successive prime gaps \cite{Pi1,Pi2} gives a related qualitative conclusion
by taking the leftmost pair in the argument of \cite[Section~6]{Pi1}. We use the
numbering of the arXiv versions of \cite{GHW,GKKL,HW,Lew,Pi1}.

\section{Extraction of admissible subsets}\label{sec:selection}

Let $S\subset\Z$ have $m$ elements. For a prime $p$, put
\[
 a_p=\floor{m/p},\qquad f_p(m)=m-a_p,\qquad
 w_p(m)=a_p\bigl((a_p+1)p-m\bigr).
\]
Deleting a smallest class modulo $p$, possibly empty, leaves at least
$f_p(m)$ elements. Every omission persists on passing to a subset.

\begin{lemma}\label{lem:overlap}
Let $U$ be a finite set of at least two primes with
$\sum_{p\in U} w_p(m)>m$. For some distinct $p,s\in U$ one can omit
a class modulo each of $p$ and $s$ by deleting at most $a_p+a_s-1$
elements of $S$.
\end{lemma}

\begin{proof}
If a class modulo some $p\in U$ contains fewer than $a_p$ elements, delete
it and a smallest class for any other $s\in U$. Otherwise let $b_p$ count
the classes of size $a_p$ modulo $p$. Then
\[
 m\ge b_pa_p+(p-b_p)(a_p+1)=(a_p+1)p-b_p.
\]
Thus at least $a_pb_p\ge w_p(m)$ elements lie in classes of size $a_p$.
Summing over $U$ counts some element twice. The union of the two
corresponding classes has the asserted size bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:extract}]
For $p\mid q$, the set $qB$ occupies only the zero class modulo $p$.
For $p\nmid q$, multiplication by $q$ permutes the classes.
As $f_2(295)=148$ and $f_3(148)=99$, it suffices in all three cases
to start with $99$ elements and arrange omissions at the primes
$5\le p\le47$. Every larger prime exceeds $50$.

Write $m\xrightarrow{p}m'$ for deletion of a smallest class modulo $p$,
and label a simultaneous deletion from Lemma~\ref{lem:overlap} by $[p,s]$.
At each stage discard any surplus to leave exactly the indicated size.
Begin with
\[
 99\xrightarrow{5}80\xrightarrow{17}76\xrightarrow{7}66
   \xrightarrow{23}64\xrightarrow{13}60.
\]
Since $w_{11}(60)+w_{37}(60)+w_{41}(60)=30+14+22>60$, we may
choose two of these three primes for a simultaneous deletion.

\smallskip
\noindent\emph{Case 1.} The pair is $\{11,u\}$, where $\{u,v\}=\{37,41\}$.
Use
\[
 60\xrightarrow{[11,u]}55\xrightarrow{19}53\xrightarrow{29}52
   \xrightarrow{[v,43]}51\xrightarrow{[31,47]}50.
\]
The last two steps follow from
$w_v(52)+w_{43}(52)\ge22+34>52$ and
$w_{31}(51)+w_{47}(51)=11+43>51$.

\smallskip
\noindent\emph{Case 2.} The pair is $\{37,41\}$. Use
\[
 60\xrightarrow{[37,41]}59\xrightarrow{31}58
   \xrightarrow{[43,47]}57\xrightarrow{29}56
   \xrightarrow{19}54\xrightarrow{11}50.
\]
Here $w_{43}(58)+w_{47}(58)=28+36>58$.
Both cases exhaust the required primes.
\end{proof}

\subsection*{Comparison with single deletions}
For a finite set $U$ of primes let $F(U)$ be the least initial size
certified to leave $50$ elements by applying each $f_p$, $p\in U$, once
in an optimal order. Since $f_p(m)=\lceil m(p-1)/p\rceil$,
\[
 \min\{m:f_p(m)\ge t\}=t+\floor{\frac{t-1}{p-1}}.
\]
Conditioning on the first deletion gives $F(\varnothing)=50$ and
\[
 F(U)=\min_{p\in U}\left(t_p+\floor{\frac{t_p-1}{p-1}}\right),
 \qquad t_p=F(U\setminus\{p\}).
\]
For $U=\{p\le50:p\text{ prime},\ p\nmid q\}$ this recurrence gives
$303,152,102$ for $q=1,2,6$, respectively. These minima refer to the
estimate $f_p$ alone.

\section{Difference sets and densities}\label{sec:diff}

For $T\subseteq\N$ write $T_q=\{m\in\N:qm\in T\}$. Consider the condition
\begin{equation}\label{eq:meet}
 T\cap\Delta(H)\ne\varnothing
 \quad\text{for every admissible }H\subset\Z\text{ of size }50.
\end{equation}

\begin{proposition}\label{prop:transfer}
Suppose that $T$ satisfies \eqref{eq:meet} and $(q,r)$ satisfies
\eqref{eq:thresholds}. Then $T_q$ is $\Delta_r^*$ and satisfies
\eqref{eq:dens} in place of $R_q$.
\end{proposition}

\begin{proof}
For any $r$-element set $A$, choose $B$ as in Theorem~\ref{thm:extract}.
Then $T$ meets $\Delta(qB)=q\Delta(B)\subseteq q\Delta(A)$.

For the density assertion let $E$ be any $\Delta_r^*$ set. Starting
with $F=\varnothing$, adjoin to $F$ the least nonnegative integer outside
$F+(E\cup\{0\})$ as long as one exists. The chosen integers increase,
and $\Delta(F)$ avoids $E$. Hence the process terminates with
\[
 |F|\le r-1,\qquad F+(E\cup\{0\})=\Z_{\ge0}.
\]
Counting in $[0,N]$ gives $N+1\le(r-1)(1+|E\cap[1,N]|)$, whence
$|E\cap[1,N]|\ge\lfloor N/(r-1)\rfloor$.
Put $D=\max F$. For $b\ge0$ and $L>D$ integral, each integer in
$(b+D,b+L]$ has the form $f+e$ with $f\in F$ and
$e\in E\cap(b,b+L]$. Thus
\[
 (r-1)|E\cap(b,b+L]|\ge L-D.
\]
Take the infimum over $b$ and then the lower limit after division by $L$.
Apply this with $E=T_q$.
\end{proof}

\subsection*{Plausible pairs}
A set $\cA\subseteq\Z^2$ is $(2,50)$-plausible if it is invariant under
$(x,y)\mapsto(x+t,y+t)$ for all $t\in\Z$ and under interchange of
coordinates, and contains a pair of distinct elements of each admissible
$50$-element set. In \cite[(1.1)]{GKKL}, $\delta(2,50)$ is defined as
the minimum of $\liminf_{N\to\infty}|\cA\cap[-N,N]^2|/(2N)^2$ over
such $\cA$.

\begin{proof}[Proof of \eqref{eq:pairrange}]
For a plausible $\cA$, put $T=\{d\in\N:(0,d)\in\cA\}$. By the two
symmetries, $T$ satisfies \eqref{eq:meet}. Writing $n=2N+1$ and counting
both orientations of each difference, we obtain
\begin{align*}
 |\cA\cap[-N,N]^2|
 &\ge 2\sum_{\substack{d\in T\\d<n}}(n-d)
  =2\sum_{j=1}^{n-1}|T\cap[1,j]|\\
 &\ge 2\sum_{j=1}^{n-1}\floor{\frac{j}{294}}
  =\frac{n^2}{294}+O(n),
\end{align*}
by Proposition~\ref{prop:transfer} with $q=1$. This gives the lower bound.
For the upper bound \cite[Lemma~3.1]{GKKL}, take $x\equiv y\pmod{210}$.
An admissible set meets at most
$(2-1)(3-1)(5-1)(7-1)=48$ classes modulo $210$, so this relation
is plausible and has density $1/210$.
\end{proof}

\section{Consecutive prime gaps}\label{sec:prime}

Write $\mathsf L(k)$ for the following assertion. For each $Q\in\N$ and
distinct integers $c_1,\ldots,c_k$ such that
$\prod_{i=1}^k(Qt+c_i)$ has no fixed prime divisor, there are infinitely
many $t\in\N$ for which at least two of the $Qt+c_i$ are prime.
We use $\mathsf L(50)$, the common-leading-coefficient case of
$\operatorname{DHL}^{*}(50;2)$ in \cite[Lemma~2 and Appendix~A]{Ford},
following \cite[Theorem~16(i)]{Polymath}.

\begin{lemma}\label{lem:isolate}
Assume $\mathsf L(k)$. Let $H\subset\Z$ be admissible with $|H|=k$,
$\min H=0$ and $\max H=D$. There is a fixed $B\subseteq H$ of size
at least two such that, for every $M\in\N$, infinitely many $x\in\N$
satisfy
\begin{equation}\label{eq:block}
 [x-M,x+D+M]\cap\mathbb P=x+B,
\end{equation}
where $\mathbb P$ denotes the primes. In particular,
$\Delta(H)\cap\Pm\ne\varnothing$.
\end{lemma}

\begin{proof}
Fix $M$. For each $e\in([-M,D+M]\cap\Z)\setminus H$, choose a distinct
prime $\ell_e>D+M$. Put $Q=\prod_e\ell_e$ and choose $b$ by the Chinese
remainder theorem so that $b\equiv-e\pmod{\ell_e}$ for all $e$.
The forms $Qt+b+h$, $h\in H$, have no fixed prime divisor of their
product. Indeed, modulo $\ell_e$ they reduce to $h-e$, with
$0<|h-e|\le D+M<\ell_e$. Modulo a prime $\ell\nmid Q$, the shift
$Qt+b$ ranges over every class, so admissibility of $H$ applies.

By $\mathsf L(k)$ infinitely many $x=Qt+b$ yield at least two primes in
$x+H$. For all sufficiently large such $x$, each $x+e$ exceeds its divisor
$\ell_e$. Thus \eqref{eq:block} holds with some subset of $H$ of size at
least two. For this $M$ one such subset occurs infinitely often. By
finiteness, a single $B$ works for unboundedly many $M$ and hence, by
restriction, for every $M$. If $b_1<b_2$ are the least two elements of
$B$, then $x+b_1,x+b_2$ are consecutive primes and the preceding prime
is less than $x-M$. Hence $b_2-b_1\in\Pm$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gaps}]
Translation preserves admissibility and differences. Lemma~\ref{lem:isolate}
with $k=50$ gives \eqref{eq:meet} for $T=\Pm$. Apply
Proposition~\ref{prop:transfer}.
\end{proof}

In \eqref{eq:block} the two large exterior gaps flank the entire block.
For $|B|>2$ the first and last internal gaps need not coincide.
For three consecutive primes exceeding $3$, the consecutive gaps $u,d$
satisfy $3\mid ud(u+d)$ since two of the primes agree modulo $3$.
Thus, for $d\equiv0,2,4\pmod6$, the possible residues of $u$ modulo $6$
lie in $\{0,2,4\}$, $\{0,4\}$ and $\{0,2\}$, respectively. For each
$d\in\Pm$, at least one of the indicated classes contains arbitrarily
large preceding gaps.

\begin{corollary}\label{cor:progressions}
If $d_j$ is the $j$th element of $\Pm\cap6\N$ in increasing order, then
$d_j\le588j$ and $d_1\le510$. The set $\Pm\cap6\N$ contains finite
arithmetic progressions of every length.
\end{corollary}
\begin{proof}
Take $q=6$ and $N=98j$ in \eqref{eq:dens}. For $j=1$ use
Theorem~\ref{thm:lists}. Apply Szemer\'edi's theorem \cite{Sz} to $R_6$
and dilate the resulting progressions by $6$.
\end{proof}

\subsection*{Explicit tuples}
The following table specifies three tuples by their omitted classes.
For a row $(k,q,L)$ with entries $r_p$, put
\[
 K=\{j\in\Z\cap[0,L]:j\not\equiv r_p\pmod p
               \text{ for every specified }r_p\},\qquad H=qK.
\]
Each row specifies $r_p$ precisely for the primes $p\le k$ with $p\nmid q$.
\begin{center}
\small
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}lrrrrrrrrrrrrrrr@{}}
\toprule
$(k,q,L)$ & $2$&$3$&$5$&$7$&$11$&$13$&$17$&$19$&$23$&$29$&$31$&$37$&$41$&$43$&$47$\\
\midrule
$(50,1,246)$&1&2&2&5&10&11&1&9&5&9&14&1&1&9&18\\
$(50,6,85)$&--&--&3&6&6&8&4&15&4&4&27&13&6&15&15\\
$(37,6,58)$&--&--&4&4&4&11&15&15&14&15&15&9&--&--&--\\
\bottomrule
\end{tabular}
\end{center}

\begin{proof}[Proof of Theorem~\ref{thm:lists}]
Direct counting in each row gives $|K|=k$ and $0,L\in K$. Thus $H$
is admissible and has diameter $qL$. The first row recovers the standard
tuple of diameter $246$ \cite{MIT}. Every dilation $aH$ is admissible,
since a prime dividing $a$ sees only the zero class and multiplication by
$a$ permutes the classes at all other primes. Apply Lemma~\ref{lem:isolate}
to the first two rows. We have $\Delta(aH)\subseteq\{aqj:1\le j\le L\}$,
and the first row gives only even values of $j$.

For the extremal assertion translate the least element to zero and
divide by $6$. For $L=84,85$ enumerate the $50$-element subsets of
$\{0,\ldots,L\}$ containing $0$ and omitting a class modulo each prime
$5\le p\le47$. The following recursion specifies the finite computation.
Start with $S=\{0,\ldots,L\}$ and an empty set of outputs.
\begin{enumerate}
\item Discard $S$ if $0\notin S$ or $|S|<50$.
\item If all omissions hold, insert every $50$-element subset of $S$
containing $0$ into the output set and return.
\item Otherwise choose any prime in the indicated range for which
$S$ meets every class. Recurse on $S\setminus(c+p\Z)$ for $0\le c<p$.
\end{enumerate}
Every branch strictly decreases $|S|$, and each admissible choice after
scaling survives at least one branch. Conversely, every output has the
required omissions. Direct enumeration gives no output at $84$ and
twelve at $85$, in six reflection pairs. For each of the twelve sets $K$,
forming the differences $y-x$ for $x<y$ in $K$ gives
$\Delta(K)=\{1,\ldots,85\}$. Rescaling proves the assertion.
\end{proof}

\begin{remark}
Under $\mathsf L(37)$, the third row gives
$\Pm\cap\{6a,12a,\ldots,348a\}\ne\varnothing$ for all $a\in\N$.
The hypothesis here concerns the fixed progressions in
Lemma~\ref{lem:isolate}. Theorems~\ref{thm:gaps} and~\ref{thm:lists}
use only $\mathsf L(50)$.
\end{remark}

\subsection*{Isolation at distance two}
Write $\Omega(n)$ for the number of prime factors of $n$ counted with
multiplicity. A prime $p$ is a \emph{Chen prime} if $\Omega(p+2)\le2$.
Lewulis's theorem gives the following two-sided isolation property.

\begin{proposition}\label{prop:chen}
Let $C(x,M)$ count Chen primes $p\le x$ for which $p-j$ and $p+2+j$
are composite for every $1\le j\le M$. For fixed $M\in\N$ we have
$C(x,M)\gg_M x/\log^2 x$. More generally, for fixed $c,\varepsilon>0$,
\[
 C(x,\lfloor c\log\log x\rfloor)\gg_{c,\varepsilon}
 \frac{x}{(\log x)^{2+c+\varepsilon}}.
\]
\end{proposition}
\begin{proof}
Put $Q=\prod_{\ell\le M+1}\ell$, the product being over primes. For
$p\equiv-1\pmod Q$, both $p$ and $p+2$ are coprime to $Q$.
By \cite[Corollary~1.4]{Lew}, the number of Chen primes $p\le x$ in
this progression is $\gg_A x/(Q\log^2 x)$ whenever
$Q\le(\log x)^A$, for fixed $A>0$ and sufficiently large $x$.
For $1\le j\le M$ each prime divisor of $j+1$ divides $Q$, hence divides
both $p-j$ and $p+2+j$. If $p>2M+1$, these divisors are proper.
Discarding $O(M)$ primes proves the first assertion. For
$M=\lfloor c\log\log x\rfloor$, the prime number theorem gives
$\log Q=(c+o(1))\log\log x$. Take $A=c+\varepsilon$ in the same bound
and absorb the $O(M)$ exceptions.
\end{proof}

\subsection*{Computational verification}
The script \nolinkurl{verify_prime_gap_certificates_revised.py} checks
the deletion sequences, the recurrence for $F$ and the tuple certificates.
It uses bit masks and branches on a modulus with the fewest viable children.

\subsection*{Acknowledgments}
An unsigned review of an earlier manuscript, dated 16 December 2026,
supplied the joint residue-class deletion argument and suggested the
applications to density and plausible pairs. The author used OpenAI's
ChatGPT for mathematical exploration, drafting and computational checks.

\end{document}